\documentclass{amsart}
\usepackage[a4paper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\EE}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\title[Small additive bases and higher energy]{Small Additive Bases with Bounded Higher Energy\\and Applications to Binary Storage}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{25 December 2026\quad Preprint}
\hypersetup{pdftitle={Small Additive Bases with Bounded Higher Energy and Applications to Binary Storage},pdfauthor={C. M. Hong},pdfsubject={Additive bases, higher energy, binary linear storage, parity queries, covering codes}}
\begin{document}
\begin{abstract}
Let $h\ge2$ be fixed and let $G$ be a finite abelian group of order $n^h$.
For any $t$ prescribed elements with $1\le t\le n\log n$ we construct
an order-$h$ basis for those elements of size
$O_h(t\log(2+n\log n/t)/\log n)$ and bounded normalized $h$th
energy. The order of the size bound is best possible in the worst
case even without the energy constraint. In an overlapping range
Okechukwu obtains the sharp leading constant for size alone.
We control energy by estimating joint selection probabilities along
additive relations in $2h$ positions. At order three we also bound the
cost of translates of a common template. For binary parity queries,
we use the size bound for storage and prove a matching lower bound
on the mean update cost at optimal space, even with adaptive probes.
We also construct disjoint witnesses and show that preserving
distance four can raise the cost of completing a radius-two covering
from one column to the number of missing syndromes.
Lean~4 verifies selected steps of the selection lemma, including the trial comparison and a variance bound.
\end{abstract}
\maketitle
\section{The problem and the two scales}
Write $M=|G|$, $n=M^{1/h}$, with no integrality assumption on $n$,
and let $hB$ denote the $h$-fold sumset with repetitions allowed.
For a set $B\subseteq G$ put
\[
 E_h(B)=\#\{(b_1,\ldots,b_{2h})\in B^{2h}:
            b_1+\cdots+b_h=b_{h+1}+\cdots+b_{2h}\}.
\]
The diagonal alone contributes $|B|^h$. All logarithms are natural
and $n$ is sufficiently large in terms of the fixed parameters.

\begin{thm}\label{main}
Put $F(t)=t\log(2+n\log n/t)/\log n$. For every $T\subseteq G$
of size $1\le t\le n\log n$ there exists $B$ such that
\[
 T\subseteq hB,\qquad |B|\ll_h F(t),\qquad E_h(B)\ll_h |B|^h.
\]
For each such $t$ there is a $T$ requiring $|B|\gg_h F(t)$, even
if no energy bound is required.
\end{thm}

At $t=n$ the worst-case size is of order $n\log\log n/\log n$.
At $t=n\log n$ it is of order $n$. In particular, for any
$t=o(n\log n)$ the additional energy required to cover those $t$
points can be made $o(n^h)$. If $A$ already has energy $O(n^h)$,
the energy of $A\cup B$ then exceeds that of $A$ by $o(n^h)$.
This follows by taking $2h$th roots and using the triangle
inequality below. The construction can use separate sets for
the $h$ summands, or the same union for all of them.

\paragraph{What is known about size.}
Erd\H os and Newman \cite{EN} asked how economically a specified
set can be covered by pair sums. Alon, Bukh and Sudakov
\cite[Theorem~1.4 and Corollary~1.5]{ABS} established the critical
pair scale for many groups, including finite abelian groups.

A closer comparison at every fixed order is Okechukwu's preprint
\cite[Theorem~1.2]{Oke}. In our notation, put
$v=\log(n\log M/t)$. When $v\to\infty$ and $v=o(\log M)$,
his result for Latin hypercubes gives the worst-case minimum size
of a single list used on all axes as
\[
 \left(\frac{h^2}{h-1}+o(1)\right)\frac{tv}{\log M}
       =\left(\frac h{h-1}+o(1)\right)F(t).
\]
Indeed $v=\log(n\log n/t)+\log h$, and the group addition
table is a Latin hypercube. This includes $t=\lfloor n\rfloor$.
Two parts of our range fall outside the hypotheses of that asymptotic.
When $t=\Theta(n\log n)$, we have $v=O_h(1)$ and $F(t)=\Theta_h(n)$.
When $t\le n^{1-\varepsilon}$ for fixed $\varepsilon>0$,
we have $v\ge\varepsilon\log n+\log\log M$, so $v$ is not
$o(\log M)$. These comparisons concern the range of
\cite[Theorem~1.2]{Oke} alone. We claim neither priority for the
size scale nor a sharp constant under the energy constraint.

There is also a methodological overlap. Okechukwu
\cite[Sections 3--5]{Oke} uses rows with many hits and a second
moment for witnesses through a specified symbol. Here we need
the probability that all $2h$ positions of a random additive
relation belong to the selected population $S$. The positions are
pairwise uniform but jointly constrained. Equation~\eqref{joint}
of Lemma~\ref{selection} bounds their joint selection probability
after averaging over positions. Step~2 uses this estimate to
control $E_h(S)$ before the final sample is drawn. Counting
witnesses for one symbol alone does not give this estimate.

Even an asymptotically sharp size bound by itself does not
certify the energy of a given cover. For example, consider cyclic
groups and a sequence of covers of sizes $b\to\infty$ with
$b=o(M)$. Adjoin an interval of length $m=\lfloor b^\theta\rfloor$
where $h/(2h-1)<\theta<1$. The size increases by $o(b)$, but
the interval has at most $hm$ distinct $h$-sums. Cauchy--Schwarz
gives energy at least $m^{2h-1}/h$, which divided by $b^h$
tends to infinity. This observation concerns the size guarantee
alone and makes no assertion about the energy of any particular
construction in \cite{Oke}.

The application to the square-mean problem requires a starting
set that already covers almost the whole group. Theorem~\ref{main}
supplies the repair only.

\paragraph{Two elementary estimates.}
For a probability measure $\nu$ write $E_h(\nu)$ for the
probability of the same equation on independent samples. With
unnormalized Fourier sums, $E_h(\nu)$ is the average of
$|\widehat\nu|^{2h}$ on the dual group. The formula extends to
nonnegative masses by homogeneity. Pointwise domination of masses
preserves the order of their energies by counting. Consequently
$E_h(\bigcup B_i)^{1/(2h)}\le\sum E_h(B_i)^{1/(2h)}$ by the
Fourier triangle inequality.

For $b$ independent samples from $\nu$, the expected energy of
their support is at most
\begin{equation}
 C_h (b^h+b^{2h}E_h(\nu)).                                      \label{sample}
\end{equation}
Here is a justification that also treats partially repeated indices.
Use the counting measure of the sample with multiplicities. At a
character, subtract the mean of each phase. In the $2h$th absolute
moment of the centered sum every index occurring only once has
zero expectation. At most $h$ different indices remain, giving
$O_h(b^h)$. By the triangle inequality in the joint space of
characters and samples, the resulting upper bound is
$O_h(b^h+b^{2h}E_h(\nu))$, as claimed. For the uniform
measure on $G$, $E_h(\nu)=1/M$.

\paragraph{From bases to storage.}
For a binary workload the masks of stored parities are additive generators. Section~\ref{parity} shows why the number of such generators alone can conceal expensive updates. Section~\ref{binary} imposes a different constraint on the same additive representation problem by requiring the generators to avoid short dependencies. The two applications share the size theorem, while their lower bounds use different information.

\section{A selection lemma}
Let $T_y$ be disjoint cells indexed by $t$ targets. Their union
is $U$. Think of the points of $T_y$ as possible differences
between a target $y$ and a sum of $h-2$ anchors. A sum $a+c$
in a cell will cover its target. The two remaining sets of
summands are chosen jointly.

\begin{lem}\label{selection}
Let $b,t,L$ be integers with $n^{4/5}\le b\le 2n$, $t\ge n^{4/5}$,
$1\le L\le\log n$, and $t/L\le 2b$. Put $u=|U|/M$.
Suppose $0<u\le n^{-4/5}$ and
\[
 p=\Prb\{\mathrm{Bin}(b,u)=L\}\ge n^{-1/(20h)}.
\]
Assume $|T_y|\ge |U|/(2t)$ for at least $0.95t$ indices.
There are sets $A,C$ of size $O_h(b)$ and energy $O_h(b^h)$
such that $A+C$ meets at least half the cells.
\end{lem}

\begin{proof}
Take independent uniform $c_1,\ldots,c_b$ and put
\[
 S=\{a:\#\{j:a+c_j\in U\}=L\},\qquad C=\{c_1,\ldots,c_b\}.
\]
The argument has two tasks. We must control the energy of $S$
and show that most large cells receive their share of the hits.
All estimates below are uniform in the shapes of the cells.

\medskip\noindent
\emph{1. Joint counts at random translates.}
For fixed $a_1,\ldots,a_\ell$ and uniform $c$, compare the
indicators of $a_i+c\in U$ to independent Bernoulli variables
of mean $u$. The total variation distance is at most
\[
 C_\ell\left(u^2+\sum_{i<j}
       |(U-a_i)\cap(U-a_j)|/M\right).
\]
Indeed the total mass on outcomes with two or more successes is
bounded by the pair sums. For singleton outcomes subtract these
multiple hits from the common marginals, and use total mass one
for the empty outcome. If the $a_i$ are pairwise independent
uniform variables, the mean of each intersection term is $u^2$.
For $b$ independent trials the error is therefore $O_\ell(bu^2)$
after averaging, by replacing one trial at a time. In particular,
for fixed $\ell\le2h$,
\begin{equation}
 \Prb(a_1,\ldots,a_\ell\in S)=p^\ell+O_h(bu^2).                \label{joint}
\end{equation}
The $a_i$ are pairwise independent uniform variables, independent
of the sampled list. The probability averages over both the positions
and the list. We first compare the laws conditional on all the
positions, then average the bound. In particular, there is no
claim of decorrelation for a prescribed tuple of shifts.

\medskip\noindent
\emph{2. Size and energy of the selected population.}
The expected size of $S$ is $pM$. Equation \eqref{joint} for
two positions gives variance $O(bu^2M^2)$. Choose $2h-1$
uniform independent positions and solve the additive equation
for the last one. Every two positions are independent uniform,
including pairs involving the last position, since $h\ge2$.
There are $M^{2h-1}$ such tuples. Thus
\[
 \EE E_h(S)=M^{2h-1}(p^{2h}+O_h(bu^2)).
\]
Since $bu^2\le 2n^{-3/5}=o(p^{2h})$, with probability tending
to one $pM/2\le |S|\le 2pM$. With probability at least $0.95$
we have both $E_h(S)\ll_h M^{2h-1}p^{2h}$ and
$E_h(C)\ll_h b^h$ by Markov and \eqref{sample}. On the intersection,
the uniform probability on $S$ has energy $O_h(1/M)$.
To justify the pairwise assertion in an arbitrary group, fix any
two positions and all but one of the other positions. The last
coefficient is $1$ or $-1$, so there is exactly one completion.
Every ordered pair occurs $M^{2h-3}$ times, including pairs
with equal entries. This also covers groups of exponent two.

\medskip\noindent
\emph{3. The share of a single cell.}
Fix an index with $|T_y|\ge |U|/(2t)$. Work inside a subset
$D_y\subseteq T_y$ of size $\lceil |U|/(2t)\rceil$, without
changing $U$ or the definition of $S$. Put $v=|D_y|/M$,
$f=v/u$. At least $0.95t$ disjoint cells have positive
size, so $|U|\ge0.95t$. Rounding up in the definition of $D_y$
therefore gives
\[
 \frac{1}{2t}\le f=\frac{|D_y|}{|U|}
 \le\frac{1}{2t}+\frac{1}{|U|}<\frac{2}{t},\qquad v=fu.
\]
For $N_y(a)=\sum_{j=1}^b\ind_{D_y}(a+c_j)$ write
\[
 Z=M^{-1}\sum_{a\in S} N_y(a),\qquad
 W=M^{-1}\sum_{a\in S}\ind_{\{N_y(a)>0\}} .
\]
With $p_-=\Prb(\mathrm{Bin}(b-1,u)=L-1)$, conditioning on
the $L$ hits of a fixed shift gives
\[
 \EE Z=bvp_-=pLf,\qquad
 \EE W=p(1-(1-f)^L)\ge(1-(L-1)f/2)\EE Z .
\]
The last bound is the first two terms of inclusion--exclusion.

We need a relative second moment even for very small cells.
Take independent uniform positions $a,a'$ and expand $Z^2$
with designated indices $j,j'$. For $j=j'$ the contribution
is at most $bv^2$ by conditioning on $c_j$. For $j\ne j'$ put
\[
 D=\{a+c_j\in D_y,\ a'+c_{j'}\in D_y\}.
\]
Then $\Prb(D)=v^2$. Under $D$, the pairs $(a,c_j)$ and
$(a',c_{j'})$ are independent and each individual coordinate
is uniform on $G$. Let $X$ be the event that $a+c_{j'}$ or
$a'+c_j$ belongs to $U$, and let $R$ require exactly $L-1$
hits at each position among the other $b-2$ trials. We use
\[
 \Prb(a,a'\in S\mid D)
 \le \Prb(X\mid D)+\Prb(R\mid D)
 \le 2u+\Prb(R\mid D).
\]
This is an event inclusion. Conditioning further on $X^c$
could bias the difference $a'-a$.

For fixed $a,a'$ the two hit indicators in a remaining trial
have joint success probability
$\theta=|(U-a)\cap(U-a')|/M$. Their total variation distance
from the product law is exactly $2|\theta-u^2|$ by the four
possible outcomes. Since $\EE(\theta\mid D)=u^2$, replacing
one remaining trial at a time costs at most $4(b-2)u^2$ on
average. Adding one Bernoulli trial changes a binomial point
probability by at most $u$, hence its square by at most $2u$.
Consequently
\[
 \EE Z^2\le bv^2+b(b-1)v^2\big(p_-^2+4u+4(b-2)u^2\big).
\]
The normalization is important. Since $p_-=pL/(bu)\ge
\tfrac12 n^{-1/5-1/(20h)}$,
\[
 \frac{\operatorname{Var} Z}{(\EE Z)^2}
 \le\frac{1/b+4u+4bu^2}{p_-^2}
 \ll n^{-1/5+1/(10h)}\le n^{-3/20}.
\]
Using $W\le Z$ and $Lf\le2\log n/t$ in the mean comparison
gives $\operatorname{Var} W/(\EE W)^2=O_h(n^{-3/20})$ as well.
For large $n$, $\EE W\ge3pL/(8t)$, so
$\Prb(W<pL/(4t))=O_h(n^{-3/20})$ by Chebyshev.

\medskip\noindent
\emph{4. Choosing the shifts.}
The expected fraction of large cells failing Step 3 tends to zero.
By Markov one can fix the sample so the bounds in Step 2 hold and
at least $0.9t$ cells succeed. Each of these cells is met by
$a+C$ for at least the fraction $L/(8t)$ of $a\in S$.
This is a fraction of the population $S$, since
$MW/|S|\ge L/(8t)$ by the upper bound on $|S|$.
Draw $\lceil 64t/L\rceil\le128b+1$ independent uniform points from $S$
to form $A$. The expected number missed among these good cells
is at most $te^{-8}$. At the same time \eqref{sample} and
Step 2 give $\EE E_h(A)\ll_h b^h$. Markov's inequality on both
counts gives a simultaneous choice. The probability of missing
more than $0.4t$ good cells is at most $e^{-8}/0.4$, and the
energy exceeds four times its mean with probability at most
$1/4$. Neither event need occur. Discarding repetitions at
this last step preserves coverage and cannot increase energy.
\end{proof}

\section{Construction and lower bound}
\begin{proof}[Proof of Theorem \ref{main}]
\emph{1. Parameters for one stage.}
Write $w=n\log n/t$. Fix $w_0=w_0(h)$ sufficiently large.
For $1\le w<w_0$, partition the targets into a bounded number
of sets of size at most $\lfloor n\log n/w_0\rfloor$. Bounds
of order $O_h(n)$ on the total size and $O_h(n^h)$ on energy
suffice in this range, since $F(t)\asymp_h n$.
For $w\ge w_0$ take
\[
 L=\left\lfloor\frac{\log n}{1000h^2\log w}\right\rfloor .
\]
If $L<2$, then $F(t)\gg_h t$. For each target choose its first
$h-1$ summands independently uniformly and set the last by
subtraction. Within each slot the points are independent uniform.
Here $t\le n^{1-1/(2000h^2)}\log n=o(n)$.
Equation \eqref{sample} and the triangle inequality give size
$O_h(t)$ and energy $O_h(t^h)$ for a simultaneous choice.

Otherwise take $b=\lfloor t/L\rfloor$. Then
$n^{4/5}\le b\le n$ for large $n$. In fact $w\le n^{1/(2000h^2)}$
and
\[
 \frac{1}{2w}\le\frac bn\le\frac{t}{nL}
      \le\frac{2000h^2\log w}{w}.
\]
We have $b\asymp_h F(t)$.

\medskip\noindent
\emph{2. Anchors.}
Take $h-2$ independent lists of $b$ independent uniform elements.
For each $y\in T$ the cell consists initially of all
$y-z_1-\cdots-z_{h-2}$ with one entry of each list. For $h=2$
it contains $y$ alone. There are $t b^{h-2}$ indexed entries.
Two entries with different index tuples agree with probability
$1/M$, by conditioning on a variable present in only one of
them. With identical indices and distinct targets they cannot
agree. The expected number of pairs of coincident entries is
at most $(t b^{h-2})^2/(2M)=o(t b^{h-2})$.
Discard every occurrence of repeated values. Markov and
\eqref{sample} give a simultaneous choice for which each anchor
support has energy $O_h(b^h)$ and the total loss is $o(t b^{h-2})$.
At least $0.95t$ cells retain half their entries for large $n$.

\medskip\noindent
\emph{3. Hitting enough cells.}
With $U$ their disjoint union,
$u=(1-o(1))t b^{h-2}/M\le (\log n)/n$.
The mean $\mu=bu$ satisfies
\[
 (2w)^{-h}\le\mu/L\le(2000h^2\log w/w)^h\le1,
\]
by increasing $w_0$. For the lower inequality use
$\mu/L=(1-o(1))(t/(Ln))(b/n)^{h-1}$ and
$t/(Ln)\ge 1000h^2\log(w)/w$. Since $\binom bL\ge(b/L)^L$ and
$(1-u)^b\ge e^{-2\mu}$, we obtain
\[
 p\ge(\mu/L)^L e^{-2\mu}
    \ge \exp\{-L(h\log(2w)+2)\}\ge n^{-1/(20h)}.
\]
Lemma \ref{selection} covers at least half the
targets using these anchors, $A$ and $C$.

\medskip\noindent
\emph{4. Iteration and normalization.}
Repeat on the uncovered targets. The function $F$ increases and
$F(t/2)/F(t)$ is at most a constant less than one for $w\ge1$
(use $\log(2+2w)\le\log(2+w)+\log2$).
Sizes sum to $O_h(F(t))$, and the sum of the $2h$th roots of
the energy bounds is $O_h(\sqrt{F(t)})$. Thus
$E_h(B)\ll_h F(t)^h$. If necessary pad to size at least $F(t)$
by adjoining a random list of $\lceil 2F(t)\rceil$ uniform points.
It has expected energy $O_h(F(t)^h)$ and loses $o(F(t))$ points
in expectation to repetitions, since $F(t)=O(n)$.
Here only internal repetitions of the padding list matter, since
the union contains its support whether or not it meets the earlier
cover. The expected loss is at most $\binom{\lceil2F(t)\rceil}{2}/M$,
and Markov gives the size and energy requirements simultaneously.
This proves the stated normalized bound.

\medskip\noindent
\emph{5. Necessity of the size scale.}
There are at most $(M+1)^b$ sets with at most $b$ elements.
Each covers at most $b^h$ points. A uniform $t$-subset is
covered by some such set with probability at most
\[
            (M+1)^b(b/n)^{ht}.
\]
Take $b=\lfloor cF(t)\rfloor$. For a sufficiently small constant
$c>0$, $\log(w/(c\log(2+w)))\ge\tfrac12\log(2+w)$ for
all $w\ge1$. Since $\log(M+1)\le 2h\log n$, the displayed bound
is strictly below one for $b\ge1$ and $c<1/4$. The case $b=0$
is immediate.
\end{proof}

\section{Common templates and complete fibers}
At order three, repair of many translates has a further parameter.
A template of large internal energy may cost more than its size
suggests. Define $a=\max(1,E_3(P)^{1/3})$ for $P\subseteq G$.
By the diagonal $|P|\le a$.

\begin{thm}\label{template}
Let $|G|=n^3$, $1\le a\le n$, and $X\subseteq G$. If
\[
         |X|\le \frac{n\log n}{\log(2+a)},
\]
then $X+P\subseteq 3B$ for some $B$ of size $O(n)$ and
energy $O(n^3)$. The same conclusion holds up to a fixed
factor in the hypothesis, by taking a bounded number of unions.
\end{thm}
\begin{proof}
Write $t=|X|$. If $t=O(n)$, independently split each $x$ into
$c_x+(x-c_x)$ with $c_x$ uniform. Each of the two lists has
expected third energy $O(n^3)$ and adjoining $P$ gives the claim.
In particular we may use this argument whenever $a\ge n^{1/30000}$.

For smaller $a$, split into a bounded number of initial parts
so $w=n\log n/t$ satisfies $w\ge C\log(2+a)$ and
$w\ge w_0$. The hypothesis permits this for any fixed $C,w_0$.
Choose them so $20000(\log w+\log a)/w\le 1$ throughout. At a stage put
\[
 L=\left\lfloor\frac{\log n}{10000\log(wa)}\right\rfloor,\qquad
 b=\lfloor t/L\rfloor\quad\text{when }L\ge2 .
\]
If $L<2$ then $w>n^{1/20000}/a\ge n^{1/60000}$, so the direct
argument suffices for all remaining targets.
Otherwise $b\ge n^{4/5}$, $b\le n$ and $b\ge 2a$ for large $n$.
Indeed $wa\le n^{1/20000}$ and $b/n\le t/(Ln)\le 20000\log(wa)/w$.

Take a list $V$ of $r=\lfloor b/a\rfloor$ independent uniform
anchors. The cells are the differences $x-v$ for $v\in V$,
discarding collisions. The loss is $o(tr)$ in expectation
since $tr/M=o(1)$. The set whose energy we need is $V+P$.
For a fixed frequency the sixth moment of the Fourier sum of
$V$ counted with multiplicity is $O(r^3)$ off the trivial
frequency by the singleton argument. At zero it is $r^6$.
Using the convolution as a majorant gives
\[
   \EE E_3(V+P)\ll r^3 E_3(P)+r^6|P|^6/M\ll b^3.
\]
Thus the energy and cell requirements hold simultaneously for
some $V$. For these cells $u=(1-o(1))tr/M$, so $u\le\log n/n$
and
\[
   (16aw^3)^{-1}\le bu/L\le 1 .
\]
For the lower estimate use $r\ge b/(2a)$, $t/L\ge b$ and
$b/n\ge 1/w$ for large $n$ (before flooring
$t/(Ln)\ge 10000\log(wa)/w$). For the upper estimate use
$t/(Ln)\le1$, ensured by the same initial split. The binomial
bound in Step 3 now gives $p\ge n^{-1/60}$.

Apply Lemma \ref{selection} at $h=3$. If $a'+c=x-v$ then
$a'+c+(v+p')=x+p'$ for every $p'\in P$. Hence three sets
of size $O(b)$ and energy $O(b^3)$ cover half the translates.
Continue on the rest. The stage size is bounded by a constant
times $t\log(wa)/\log n$. This decreases geometrically upon
halving $t$, and is $O(n)$ at the first stage by the initial
split. Summing sixth roots as before proves the claim.
\end{proof}

\begin{cor}
Let $\pi:G\to G/U$ be the quotient by a subgroup of order $H$
with $H^{5/3}\le n$. Suppose all missed targets lie over at
most $O(n\log n/\log(2+H))$ lower residues. They can be
covered by adding a set with third energy $O(n^3)$.
\end{cor}
\begin{proof}
Use $P=U$ and choose one lift of each residue. Then $E_3(U)=H^5$.
\end{proof}

For $H\asymp\log n$, this suffices for order
$n\log n/\log\log n$ whole fibers. In the absence of fiber
structure Theorem \ref{main} suffices for $O(n\log n)$ arbitrary
holes. Both are offline assertions. In particular the positions
of all added points are free. Neither theorem supplies an
assignment of digits on prescribed lower positions.

\section{A finite test with prescribed fibers}

To distinguish the cost of covering many targets from that of
keeping the resulting set diffuse, take $G=\mathbb Z/128^3$ and
the subgroup $P$ of order eight. Prescribe $512$ distinct fibers
above the quotient, thus $4096$ targets. Use as representatives
the interval $[0,511]$, a sample without replacement, or the
order-$512$ subgroup of the quotient. In each row fix $V$ of
size eight and $C$ of size $128$, and use the same $V,C$
for both methods. All the sets are supplied as integer lists.

The first method chooses a shift $a$ maximizing the number of
remaining representatives in $a+V+C$, breaking ties by least
representative. The second considers up to 24 shifts selected
with a fixed seed among those covering at least two remaining
representatives, or one when no shift covers two. It includes
a maximizer as an additional candidate. It minimizes the exact
increment of $E_3(A)$ among these candidates. If $f=1_A$ before
insertion, the change to the triple count on inserting $a$ is
$3 f*f*\delta_a+3 f*\delta_{2a}+\delta_{3a}$, where $\delta$
is unit point mass. Squaring the updated counts gives the score.

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 &\multicolumn{2}{c}{Maximum gain}&\multicolumn{2}{c}{Energy screened}\\
Representatives&$|A|$&$E_3(A)$&$|A|$&$E_3(A)$\\
\midrule
Interval&166&1\,704\,666\,262&246&191\,124\,126\\
Sample&162&34\,495\,434&228&134\,753\,784\\
Subgroup&179&9\,489\,571\,073&249&202\,071\,129\\
\bottomrule
\end{tabular}
\end{center}

Direct enumeration checks $X+P\subseteq A+C+(V+P)$ throughout.
For the subgroup the normalized cost of $A$ falls from
$1654.58$ to $13.09$, with $70$ additional points. For the
random sample, both costs increase. The absolute cost nearly
quadruples and $E_3(A)/|A|^3$ rises from $8.11$ to $11.37$. These are comparisons of
heuristics. The selection lemma uses a different sampling law.
The fibers were prescribed as input. Producing an initial sumset
whose omissions are confined to them remains a separate problem.

\section{Application to parity queries}\label{parity}
We now use the group of binary query masks. Adding masks corresponds to taking the parity of the associated stored bits. This gives the storage upper bound immediately from Theorem~\ref{main}. Bounding the cost of changing the data also requires control of the weights of the masks.

A table contains the values of specified parity checks on a changing binary vector. Storing one answer per query gives a single read but may force nearly half the table to change whenever a source bit flips. Storing the vector itself makes updates easy and long parities expensive. How much of the first cost survives if each read budget increases to a fixed $h\ge2$ and the table is compressed?

Let $V=\mathbb F_2^d$, $M=2^d=n^h$, and let $T\subseteq V$ be a set of $t$ query masks. On data $x\in V$, query $y$ asks for $y\cdot x$. A seed $\omega$ independent of $x$ chooses an $s$ by $d$ binary encoding matrix $A$ using $T$. The cells hold $Ax$. A query can use $\omega$, $T$, data-independent advice and fresh coins freely, and can choose at most $h$ addresses adaptively. Error is at most $\epsilon<1/2$ for every fixed $(x,y)$ over all coins. The matrix stays fixed during an update. We count necessary bit changes in this representation. We allow zero rows so that $s$ is a budget.

Write $u_j(A)$ for the Hamming weight of column $j$. The mean rewrite cost over uniformly chosen coordinates is
\[
 U(A)=d^{-1}\sum_{j=1}^d u_j(A)=|A|_1/d.
\]
A query mask may be dense. Sparsity here concerns the representation by rows. All logs are natural, except for the binary entropy $H_2$. Put
\[
 F(t)=t\frac{\log(2+n\log n/t)}{\log n},\qquad 1\le t\le n\log n .
\]

\begin{thm}\label{storage}
Fix $h,\epsilon$ as above. For each sufficiently large $d$ and each allowed $t$, there exists a workload for which every such scheme needs $s\ge cF(t)$. On the same workload, for every fixed $C>0$ and $s\le CF(t)$,
\[
 \EE_\omega U(A)\ge c_C F(t).
\]
Here $c>0$ depends on $h,\epsilon$, and $c_C>0$ may also depend on $C$. For a fixed $C$ the conclusion holds for all sufficiently large $d$ in terms of these parameters. For every workload the matching upper bound $s=O_h(F(t))$ follows from Theorem~\ref{main}, with deterministic, nonadaptive, exact reads.
\end{thm}
The upper bound uses only the size conclusion of Theorem~\ref{main}. The update lower bound comes from the decoder and the distribution of column weights. Thus at $t=n$ the worst-case mean number of bit changes is of order $n\log\log n/\log n$ at optimal space. For any given budget satisfying the theorem, a positive fraction of coordinates have expected cost at least a constant times $s$. This follows by splitting the average at half its lower bound and using $u_j\le s$.

\paragraph{Relation to earlier work.}
For the dynamic model of bit flips and linear queries see Brody and Larsen \cite{BL}. The model of linear data structures and its connection with rigidity are discussed by Dvir, Golovnev and Weinstein \cite{DGW}. Our workload is existential and can be exponentially large in the data dimension. We obtain no explicit rigidity construction. For the size of the underlying dictionary compare
\cite{ABS,Oke}. The cost studied here is distinct from finding disjoint server sets for many simultaneous reads \cite{Code}. We charge a cell for every actual changed bit and make no dynamic lower bound for a scheme which changes its representation after an update.

\subsection{From decision trees to dictionaries}
For a fixed $A$ let $D_h(A)$ be all sums of at most $h$ rows, including the empty sum.
\begin{lem}\label{tree}
For every $y\in T$,
$\Prb_\omega(y\in D_h(A))\ge 1-2\epsilon$.
Conversely, a distribution on matrices with these inclusion probabilities gives a scheme with the stated error.
\end{lem}
\begin{proof}
Fix the encoding seed, the query and all decoder coins. Give the decoder a uniform input vector. A reachable leaf specifies the values of a list of rows, selected using the preceding values. Every vector satisfying those equations traverses the same branch by induction on depth. Thus the conditional input is uniform on an affine subspace $x_0+\ker R$ where $R$ consists of the queried rows.

If $y\notin D_h(A)$ then $y$ lies outside the span of the rows of $R$, since binary coefficients are zero or one. Some $v\in\ker R$ has $y\cdot v=1$, by the equality of the row space and the annihilator of the kernel. Translation by $v$ pairs correct inputs at the leaf with incorrect ones. Success is exactly one half. For other seeds we use the bound one. Averaging gives $1-\epsilon\le (1+\Prb_\omega(y\in D_h(A)))/2$. Conversely one may store the row indices of a representation as advice, and guess a fair bit on a miss.
\end{proof}

\begin{cor}\label{lp}
For a finite allowed collection of matrices $\mathcal A$, the least worst-input error equals
\[
 \frac12\left(1-\min_{\pi}\max_{A\in\mathcal A}\pi(D_h(A)\cap T)\right),
\]
where $\pi$ ranges over probability distributions on $T$.
\end{cor}
\begin{proof}
The best minimum inclusion probability is the value of the finite matrix game with entries $\ind_{y\in D_h(A)}$. Apply finite minimax and Lemma~\ref{tree}.
\end{proof}
In particular, imposing hard limits on all column weights amounts to deleting the corresponding rows of this game. Evaluating it by enumeration is practical only in small dimensions.

\subsection{A single hard workload for many space budgets}
Set $\alpha=(1-2\epsilon)/2$. For $0\le z\le1$ define
$H(z)=H_2(\min(z,1/2))$ with $H_2(0)=0$.
For a uniformly random $t$-subset, a fixed dictionary, and $\ell=\lceil\alpha t\rceil$, sampling without replacement gives
\[
 \Prb\{|D_h(A)\cap T|\ge\ell\}
 \le 2^t\left(\frac{(s+1)^h}{M}\right)^\ell.
\]
In fact there are at most $(s+1)^h$ padded sums and we may select $\ell$ successful positions among the $t$ draws. There are at most $2^{dsH(z)}$ matrices with weight at most $zds$, by the binomial entropy bound. Multiplying these two estimates gives a finite test for the nonexistence of good sparse matrices on at least one workload.

\begin{lem}\label{sim}
For all sufficiently large $d$, some $T$ has the following property simultaneously for all integers $1\le s\le n/K$ and every matrix covering at least $\alpha t$ masks. With $z=|A|_1/(ds)$,
\[
 dsH(z)\log 2\ \ge\ \tfrac12\alpha h t\log(n/(s+1)).
\]
Here $K$ can be chosen depending only on $\alpha,h$.
\end{lem}
\begin{proof}
Choose $K$ so large that $t\log2\le\alpha ht\log(n/(s+1))/4$ in this range. At fixed $s$ the union bound just given, with the largest integer weight violating the display, gives failure probability at most $( (s+1)/n)^{\alpha ht/4}$. We need to sum over $s$. If this estimate alone were used, it would be weak for small $t$. Instead note that a nonzero matrix of weight $w$ has at most $w$ nonzero rows. Delete all zero rows. If $s'>0$ rows remain, then
\[
 ds'H(w/(ds'))\le dsH(w/(ds)),
\]
since $vH(w/v)$ is nondecreasing in $v$. The right side of the claimed inequality increases on deletion. Moreover $ds'H(w/(ds'))\ge s'\log_2 d$, since $w\ge s'$. Hence for a violating reduced matrix $s'\le \alpha ht\log n/(2\log d)$. If $t\le\sqrt n$, summing the bound for these $O_h(t\log n)$ sizes gives $o(1)$ uniformly, since $(s'+1)/n\le n^{-1/3}$ eventually. For $t>\sqrt n$, sum over at most $n$ sizes and use $(s+1)/n\le 2/K$. The all-zero matrix covers only zero, which can matter only if $\alpha t\le1$, with probability at most $t/M$. The total tends to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{storage}]
Take $T$ from Lemma~\ref{sim}, excluding the all-zero case. Let $a=n\log n/t\ge1$ and $L=\log(2+a)$, so $F=nL/a$. First suppose $s\le CF$. For $a$ sufficiently large in terms of $C,K$, we have
$s+1\le 2CnL/a\le n/K$ and
$\log(n/(s+1))\ge L/2$.
Consequently a matrix covering at least $\alpha t$ masks satisfies
$sH(z)\ge \alpha F/4$ since $d\log2=h\log n$.

When $a$ stays bounded the preceding argument need not apply at large $C$. We give a separate count. Write $a\le A_0$ with $A_0$ fixed. A small total weight makes many rows light. To cover many uniform masks a representation must use a heavy row, but a single such row could translate many sums. The following refinement counts those translations.

For $1\le s\le dn$ put $v=\max(1,s/n)$ and $\eta=\eta_0 a^{-2}v^{-2h}$. A matrix with $z\le\eta$ has at most $4h\eta s$ rows of weight exceeding $d/(4h)$. Sums without any such row have weight at most $d/4$. Counting a position for a heavy row in all other sums gives
\[
 \frac{|D_h(A)|}{M}
 \le 2^{-d(1-H_2(1/4))}+4h^2\eta s(s+1)^{h-1}/M
 \le o(1)+2^{h+1}h^2\eta_0.
\]
For the second inequality use $s+1\le 2s$, $M=n^h$ and
$s/n\le v$. The heavy-row term is at most
\[
 4\cdot2^{h-1} h^2\eta (s/n)^h
 \le 2^{h+1}h^2\eta_0 a^{-2}v^{-h}
 \le 2^{h+1}h^2\eta_0 .
\]
Also $dsH(\eta)\log2\le C_h\sqrt{\eta_0}\,t$, using $H(z)\ll\sqrt z$ and $v^{1-h}\le1$. Choose $\eta_0$ small enough in terms of $h,\alpha$. The union bound over these matrices at one size is then at most $\exp(-2t)$. Summing over $dn$ sizes costs $o(1)$ if $t\ge\sqrt n$. We may therefore require this second property of the same workload. It excludes $z\le\eta$ for every covering matrix in the bounded-$a$ regime, where $t\ge\sqrt n$ and $v\le\max(1,C\log 3)$ eventually. Here we used that $\log(2+a)/a$ decreases.

For clarity, the unconditional space bound follows first. Apply the large-$a$ argument with $C=1$ if $s\le F$. For bounded $a$ a covering matrix with $s\le n/K$ satisfies the lemma with $\log(n/(s+1))\ge\log(K/2)$, giving $s\gg F$. The other sizes are already $\gg F$. For the update bound with general $C$, the large-$a$ inequality forces $H(z)\ge\alpha/(4C)$, hence $z$ is bounded below whenever such a matrix exists. For bounded $a$ use the second property. Thus $U=sz\gg_C F$ for every matrix covering the required fraction.

By Lemma~\ref{tree}, the expected covered fraction is at least $2\alpha$. The event that it is at least $\alpha$ has probability at least $\alpha/(1-\alpha)$. This transfers the two lower bounds to random encodings. For the upper bound take $B$ from Theorem~\ref{main} with $T\subseteq hB$ and store the forms indexed by $B$. Cancel equal pairs in a representation and discard zero. At most $h$ probes suffice.
\end{proof}

\subsection{Finite reconstruction and comparison}
The following algorithm uses three probes. Initialize the rows with the coordinate vectors. Let $P$ contain zero, the rows and their pair sums. For the still unsupported masks $R$, form the histogram of $y+p$ over $(y,p)\in R\times P$. Append a most frequent value, breaking ties by smaller Hamming weight and then smaller binary integer. Recompute $R$ and repeat. The histogram counts the exact gain because a newly supported mask must use the new row once after cancellation. Each iteration gains at least one mask. Coordinate initialization permits recovery of the original data, an optional requirement outside Theorem~\ref{storage}.

For $d$ divisible by three compare storing all $4n$ requested answers, storing the nonzero masks within each of three equal coordinate blocks, and the greedy dictionary. The second scheme serves the full universe. Its $3(n-1)$ cells have update cost $n/2$ per coordinate. The table gives cells, mean rewrites and maximum rewrites, in that order. Each row uses one uniform sample without replacement, generated in \texttt{measure.py}.
\begin{center}
\begin{tabular}{r r r r}
\toprule
$d$ & Answers & Three blocks & Greedy\\\midrule
9 &$32,\ 16.22,\ 21$ &$21,\ 4,\ 4$ &$14,\ 3.44,\ 6$\\
12 &$64,\ 33.92,\ 39$ &$45,\ 8,\ 8$ &$25,\ 6.42,\ 9$\\
15 &$128,\ 62.27,\ 71$ &$93,\ 16,\ 16$ &$42,\ 12.47,\ 16$\\
18 &$256,\ 128.50,\ 144$ &$189,\ 32,\ 32$ &$73,\ 24.61,\ 32$\\
\bottomrule
\end{tabular}
\end{center}
For instance, in dimension 18 a complete table of three addresses per query would take up to $3\cdot256\cdot7=5376$ bits with zero as a dummy address. This can dominate the 73 data cells. The saving is relevant when a common query plan serves many independent vectors or is compiled once. The experiments certify feasibility only. They give neither average-case guarantees nor a construction attaining the asymptotic upper bound.

\subsection{Further questions}
An explicit workload forcing the same update cost would remove the random choice in the lower bound. For larger space budgets the entropy inequality weakens. Simultaneously minimizing address description length and data storage would require charging for the workload and for the shared query plan.

\section{Application to completion of binary covering codes}\label{binary}
Here the targets are syndromes rather than queries. A small basis suffices when one is free to introduce short dependencies. To retain a distance guarantee we instead build representations whose proper subsums avoid the old short sums. We reset the notation for the given parity check.

Write $V=\mathbb F_2^r$, $M=2^r$, and let $S$ be the distinct nonzero columns of a full-rank binary parity-check matrix. Define
\[
 P_j(S)=\left\{\sum_{x\in I}x:I\subseteq S,\ |I|\le j\right\},
 \qquad T=V\setminus P_h(S),\qquad t=|T|.
\]
The empty sum represents zero. The kernel has covering radius at most $h$ precisely when $T$ is empty. In fact, two words have the same syndrome exactly when their difference is in the kernel, and the shortest representative has minimum Hamming weight in its coset. Minimum distance at least $d$ means that no nonempty subset of fewer than $d$ columns sums to zero. We take this condition as vacuous for a zero-dimensional kernel.

We hold all original columns fixed, keep the redundancy $r$, and append a set $B$ of coordinates. This differs from optimizing length over all parity checks \cite{Cohen}. A missing syndrome can be filled by a combination of old and new columns. A choice that minimizes the number of added columns can introduce a short dependency, so we also study the constrained minimum. For the appended columns we measure
\[
 E_h(B)=\#\{(x_1,\ldots,x_{2h})\in B^{2h}:
          x_1+\cdots+x_h=x_{h+1}+\cdots+x_{2h}\}.
\]
Repetitions are permitted here. The diagonal contributes $|B|^h$. This statistic captures aggregate coincidence of ordered sums. It does not specify the number of short representations of any particular syndrome.

\subsection{A sparse extension with disjoint witnesses}
Our first result treats a set $Y$ of requested nonzero syndromes, which may equal $T$. The requested witnesses use only new columns. This feature makes them immune to deletion of original columns, although syndromes outside $Y$ may lose their old representations.

\begin{thm}\label{ext}
Let $h\ge2$ and let $S$ have no nonempty zero sum of size at most $h$. For a nonempty $Y\subseteq V\setminus\{0\}$ and an integer $f\ge0$ put $m=(f+1)|Y|$ and $b=|S|+hm$. Suppose
\begin{equation}\label{cond}
 (2^h-2)\sum_{i=0}^{h-1}\binom bi\le M/2.
\end{equation}
There is a disjoint extension $B$ of size $hm$ such that
\begin{enumerate}
\item $S\cup B$ has no nonempty zero sum of size at most $h$,
\item each $y\in Y$ has $f+1$ representations by $h$ distinct columns, with the $m$ supports pairwise disjoint over all requests,
\item $E_h(B)\le C_h(m^h+m^{2h}/M)$.
\end{enumerate}
The constant is independent of $S,Y,r$ and $f$. In particular the energy is of order $|B|^h$ for $m\le M^{1/h}$.
\end{thm}

\begin{proof}
List each request $f+1$ times, in any fixed order $y_1,\ldots,y_m$. At stage $i$, draw the first $h-1$ entries of a block independently and uniformly in $V$. Set its last entry to their sum plus $y_i$. Each nonempty proper subset of the block has a uniform sum. If it omits the last entry this follows directly. If it contains that entry the sum is $y_i$ plus the sum on the nonempty complement. The whole block has nonzero sum.

Let $D$ denote all previously accepted columns including $S$. Reject the block if any proper nonempty subset has sum in $P_{h-1}(D)$. By the union bound, conditional on every past history the rejection probability is at most the left side of \eqref{cond} divided by $M$. Thus independent retries have mean cost at most two trials. No new column can be zero or repeat an old column. Two new columns cannot coincide, since their pair is tested when $h>2$ and their sum is $y_i\ne0$ when $h=2$. A dependency of size at most $h$ introduced at this stage would either use a proper nonempty subset of the block and at most $h-1$ earlier entries, or the block alone. Both alternatives have been excluded. This proves the first two claims.

For the energy, slot $j$ consists of the $j$th entries of the accepted blocks. Let its set be $B_j$. For every history and every fixed $v$, the probability of $v$ at this slot is at most $2/M$ by the acceptance bound. Write $X_{ij}$ for the accepted value in slot $j$ at stage
$i$ and $\mathcal F_{i-1}$ for the preceding history. For
$i_1<\cdots<i_k$ and prescribed values $v_1,\ldots,v_k$, let
$A_r$ be the event $X_{i_a j}=v_a$ for $1\le a\le r$. Then
$A_{r-1}$ is measurable with respect to $\mathcal F_{i_r-1}$ and
\[
 \Prb(A_r)=\EE\!\left[\ind_{A_{r-1}}
   \Prb(X_{i_r j}=v_r\mid\mathcal F_{i_r-1})\right]
 \le (2/M)\Prb(A_{r-1}).
\]
Iteration from $\Prb(A_0)=1$ gives the pointwise joint bound
$(2/M)^k$ without conditioning on later acceptances.

Expand the energy in a slot by its $2h$ stage indices. Patterns without a singleton have at most $h$ distinct indices and contribute at most $C_h m^h$. In any other pattern, fix a singleton. Among assignments of values to its $k$ distinct indices, at most $M^{k-1}$ satisfy the sum equation, because the singleton is uniquely determined. The preceding joint bound gives probability at most $2^{2h}/M$. Consequently
\[
 \EE E_h(B_j)\le C_h(m^h+m^{2h}/M).
\]
The use of all selected stages here matters. Conditioning directly on future accepted blocks could bias the singleton.

For a nonnegative mass $a$ on $V$, the corresponding weighted energy is $M^{-1}\sum_\chi|\widehat a(\chi)|^{2h}$ by character orthogonality, with unnormalized Fourier sums. Minkowski and convexity give
\[
 E_h(B)\le h^{2h-1}\sum_{j=1}^h E_h(B_j).
\]
Taking expectations and selecting a realization proves the third assertion.
\end{proof}

\begin{cor}
For fixed $h,f$, if $|S|=O(M^{1/h})$, $t=o(M^{1/h})$ and the initial distance is at least $h+1$, there is a completion of distance at least $h+1$ with $h(f+1)t$ additional columns. It retains radius at most $h$ after any $f$ deletions among the new columns. If also $E_h(S)=O(M)$, then
\[
 E_h(S\cup B)=E_h(S)+o(M).
\]
\end{cor}
\begin{proof}
Take $Y=T$ if $t>0$. The left side of \eqref{cond} is $O_h(b^{h-1})=o(M)$. At most $f$ disjoint witnesses are destroyed, and all old columns survive. The energy of $B$ is $o(M)$, so the triangle inequality on $2h$th roots gives the upper estimate. Monotonicity gives the lower estimate. If $t=0$ use $B=\varnothing$.
\end{proof}

\paragraph{Cost and implementation.}
For fixed $h$ one can tabulate $P_{h-1}(D)$ after each accepted block by enumerating at most $\sum_{i<h}\binom bi$ subsets. The expectation bound in the proof, with the displayed pattern counts, gives a success probability of at least one half at twice that bound by Markov's inequality. An implementation can check energy by enumerating ordered $h$-tuples and summing the squared histogram. Disjointness across requests consumes $hm$ columns exactly. A smaller solution must share some columns or use shorter witnesses under these rules.

\subsection{When distance is relaxed}
The small-basis estimate of Theorem~\ref{main} gives a different tradeoff. Put $n=M^{1/h}$. If $1\le t\le n\log n$, that estimate supplies a set $B_0$ with
\[
 T\subseteq hB_0,\qquad |B_0|\ll_h F(t)=
 \frac{t\log(2+n\log n/t)}{\log n},\qquad E_h(B_0)\ll_h F(t)^h.
\]
Here $hB_0$ allows repeated summands. Remove zero and columns already present in $S$, retaining the latter in the old matrix. Pairs of equal summands cancel in characteristic two. Thus the remaining new columns complete the matrix and their energy is bounded by the same expression. For $t=o(n\log n)$ this still gives $o(M)$ additional energy when $E_h(S)=O(M)$, since $\log(2+a)/a\to0$ for $a=n\log n/t\to\infty$. This application of the prescribed-set theorem does not provide distance or disjointness. For the corresponding size-only estimates see \cite{ABS,Oke}. Theorem~\ref{ext} is independent of that estimate.

\subsection{A sharp separation at radius two}
In geometric terms a distance-four check with radius at most two is a complete cap in binary projective space \cite{DT}. A set of nonzero distinct columns is a cap precisely when it has no dependent triple. It is maximal precisely when every missing point lies on a secant. The following comparison fixes the initial cap while varying the allowable extensions.
\begin{thm}\label{sep}
Let $r\ge3$ and $1\le t<2^{r-2}$. There is a rank-$r$ binary check with exactly $t$ missing radius-two syndromes and distance at least four. Its minimum number of additional columns is one without a distance constraint and $t$ if distance four is required.
\end{thm}
\begin{proof}
Write $V=H\oplus\langle e\rangle$ with $H$ a hyperplane. Choose a nonzero $a\in H$. The coset $e+H$ partitions into pairs $\{x,x+a\}$. Take $T$ to consist of one point from each of $t$ distinct pairs. Set $S=(e+H)\setminus T$. Its size exceeds $|H|/2$. For each $z\in H$, $S$ intersects $z+S$, hence $S+S=H$. Thus $S$ spans $V$ and $P_2(S)=H\cup S$. The single nonzero columns are distinct and every triple lies in the odd coset after summation. This gives distance at least four.

The extra column $a$ reaches all of $T$, since $T+a\subseteq S$. Conversely no nonzero column of $H$ may be added while maintaining distance four. It equals a sum of two distinct old columns. Zero and duplicates are also forbidden. With every column odd, each missing odd syndrome needs its own column, and adding them all works.
\end{proof}
The ratio of the two costs attains the general upper bound $t$ for nonempty radius-two defects. Indeed, greedily add an uncovered syndrome until none remain. Each step preserves distance four by avoidance of the existing pair sums and reduces the missing count by at least one. The old check is dense and distance four is stricter than the distance-three conclusion of Theorem~\ref{ext} when $h=2$.

\subsection{Exact radius-three examples}
We initialized $S$ with the coordinate vectors and sampled uniformly among remaining columns outside $P_2(S)$ until the missing count was at most $2\cdot 2^{\lfloor r/3\rfloor}$. Starting from this fixed matrix, each greedy step appends a column maximizing newly covered syndromes, with ties decided by smaller Hamming weight and then integer value. The distance-four variant again excludes $P_2(S)$. The supplementary file records the exact matrices.

\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$r$ & $|S|$ & $t$ & Free & Distance $\ge4$ & $E_3(S)$ & $E_3(S\cup B)$\\\midrule
9 &22&11&1&1&366352&425243\\
10&29&16&2&2&955469&1263811\\
11&38&16&2&2&2210288&2789440\\
12&47&27&3&3&4019387&5432000\\
\bottomrule
\end{tabular}
\end{center}
Both cost columns are minima. The last column uses the distance-preserving extension. In all four cases the unrestricted greedy choice creates a dependent triple, despite the existence of an equally short distance-preserving solution.

To certify minimality, a single candidate $x$ contributes the mask $T\cap(x+P_2(S))$. Two candidates $x,y$ additionally contribute $T\cap(x+y+P_1(S))$. These three masks exhaust the new possibilities by cancellation. The verifier checks all unrestricted singletons where needed, and all unrestricted pairs in the last row. These lower bounds apply to both optima. The upper checks recompute every syndrome and test that no column is the sum of two others. The tests concern individual matrices and use no asymptotic approximation.

\subsection{Open range}
For $h=3$ the natural unresolved comparison is whether every sparse distance-four check with $t$ missing syndromes can be completed with $O(F(t))$ columns at the same distance. The disjoint construction costs linear size. The dense separation at radius two gives no lower bound in this sparse regime. Earlier cyclotomic batch codes \cite{Code} start with a particular prime-field family and address requests after losses. The present input is an arbitrary binary check satisfying the size and distance assumptions.

\section*{Data and reproducibility}
The companion archive \texttt{SmallBases-Supplement.zip}
is intended for the same repository record as this article.
The integer lists in \texttt{Adaptive/lex.json} and
\texttt{Adaptive/screened.json} supply the two methods in Section~5.
Run \texttt{fiber\_verify.py} in that directory for the full counts.
The binary workloads and check matrices are in the query and code
entries of \texttt{Storage\_Routes/examples.json}. That directory
contains both \texttt{measure.py} and the separate checker
\texttt{verify.py}. The selection tests in
\texttt{Adversarial/selection.py} check finite moment identities.

\section*{Formal verification in Lean}
The supplement \texttt{SmallBases\_Lean.zip} contains the Lean~4.29.0
sources, build instructions and axiom reports.
\texttt{Selection.lean} treats Steps 3 and 4 of Lemma~\ref{selection}.
It proves the cross-hit event bound, the two-indicator comparison
for any number of trials and the variance inequality from the
displayed second-moment estimate. It also proves a simultaneous
choice from bounds on the two expectations. The derivation of the
moment estimates for the selected population and the iteration in
Theorem~\ref{main} remain in the mathematical proof.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}